\documentclass[11pt]{article}
\usepackage{amsmath,amssymb}
\newtheorem{theorem}{Theorem}\newtheorem{lemma}[theorem]{Lemma}
\newenvironment{proof}{\par\smallskip\noindent\textit{Proof.} }{\hfill$\square$\par\smallskip}
\newcommand{\PP}{\mathbb P}\newcommand{\SSer}{\mathfrak S}\newcommand{\ind}{\mathbf 1}
\title{Simultaneous off-centre prime patterns for two linear forms}
\author{Hugejile Liang}\date{}
\begin{document}\maketitle
\begin{abstract}
For two distinct admissible primitive linear forms we construct $\gg X/(\log X)^2$ indices in $(X,2X]$ where the first value is prime and the second has two to five prime factors, all exceeding $X^{0.12}$. Fix $k$ distinct nonzero offsets and assign one prime and one composite to the two forms at each offset. Every assignment has $\gg H/(\log X)^k$ realizing steps up to $H$ at each constructed index. Steps are chosen separately for each assignment. We may take $H$ proportional to $X$ divided by any fixed nonnegative power of $\log X$. We use quantitative Gowers uniformity and show why the averaging estimate fails at offset zero.
\end{abstract}
{\small\noindent\textit{2020 Mathematics Subject Classification.} Primary 11N32. Secondary 11B25.\par
\par
\noindent\textit{Short title.} Off-centre prime patterns.\par}
\section{The two forms}
Let $A(t)=at+b$, $B(t)=ct+d$ with $a,c$ positive integers, integer constants, $\gcd(a,b)=\gcd(c,d)=1$, and $ad-bc\ne0$. Assume there is a residue making both odd. This is equivalent under primitivity to local admissibility, since at most two residues are lost at any odd prime. If the determinant vanishes, primitivity and positivity make the forms identical. Without parity compatibility $3t+1,3t+2$ give no common prime index for $t\ge1$.

\section{A pattern theorem with a composite centre}
Fix a nonempty set $J$ of distinct nonzero integers, $k=|J|$, $L=\max_{j\in J}|j|$, a constant $R\ge0$, and put
\[
H=\lfloor X/(4L(\log X)^R)\rfloor,\qquad I=(X,2X]\cap\mathbb Z.
\]
A word $F$ assigns $F_j\in\{A,B\}$ to each $j\in J$. Denote the other form by $G_j$. A step $1\le h\le H$ realizes the word exactly if $F_j(n+jh)$ is prime and $G_j(n+jh)$ composite for every $j$. Let $P^-(m)$ denote the smallest prime factor and $\Omega(m)$ the number of prime factors with multiplicity for $m>1$.
\begin{theorem}\label{main}
For all sufficiently large $X$ there are $\gg X/(\log X)^2$ distinct $n\in I$ with
\begin{equation}\label{centres}
 A(n)\in\PP,\quad 2\le\Omega(B(n))\le5,\quad P^-(B(n))>X^{0.12}
\end{equation}
such that each of the $2^k$ words has $\gg H/(\log X)^k$ exact realizations. Constants may depend on the forms, $J$ and $R$. One may require any fixed finite list of such offset sets at the same centres, with the steps chosen separately.
\end{theorem}
Place the sampled indices on a circle in progression order and join the prime vertices in each row cyclically. For an even number $m\ge6$ of positions take $J=\{1,\ldots,m-1\}$ and prescribe $B$ for odd offsets and $A$ for even offsets. The centre already has $A$ prime and $B$ composite. Each chord of the first polygon separates exactly one vertex of the second from all its other vertices, giving two proper crossings per chord, hence $m$ in total and no shared vertex. These statements concern the sampled progression. The step is allowed to vary. No conclusion is drawn about the omitted integers.

\section{Counting the off-centre pattern}
Use $\Lambda$ for the von Mangoldt function and $\theta(t)=\ind_{t\in\PP}\log t$ for $t\ge2$. Put
\[
T_F(n)=\frac1H\sum_{h=1}^H\prod_{j\in J}\theta(F_j(n+jh)),\qquad
\SSer_F(n)=\prod_p\frac{1-\nu_p(n)/p}{(1-1/p)^k},
\]
where $\nu_p(n)$ counts residues $h$ modulo $p$ at which at least one selected form vanishes. A zero local factor makes the product zero.
\begin{lemma}\label{uniform}
For every fixed $D>0$ one has
\begin{equation}\label{l1}
 \sum_{n\in I}|T_F(n)-\SSer_F(n)|\ll_D X(\log X)^{-D}.
\end{equation}
The extra dependencies are as in Theorem \ref{main}. These bounds need not be effective.
\end{lemma}
\begin{proof}
Choose an integer $N\asymp X$ large enough to contain all arguments in $[1,N]$, with $\exp((\log N)^{1/10})$ nonintegral (one of two consecutive choices works). Let $w=\exp((\log N)^{1/10})$ and define the local model
\[
M(t)=\prod_{p\le w}\frac{\ind_{p\nmid t}}{1-1/p}.
\]
For fixed $s\ge2$ and arbitrary $E>0$ we use
\begin{equation}\label{gowers}
\|\Lambda-M\|_{U^s[N]}\ll_{s,E}(\log N)^{-E}.
\end{equation}
For a desired saving $(\log X)^{-D}$ in the average one may take $E>D+R+k+2$. Constants may depend on the fixed offset set and on $R$. Here $U^s[N]$ is the normalized Gowers norm on an interval, equivalently the norm of the zero extension in a sufficiently large cyclic group divided by that of the interval indicator. For clarity, Proposition 4.6 of \cite{MTW} gives a stretched exponential estimate with the Siegel correction included. Theorem 2.5, equation (2.9), of \cite{TT} bounds the norm of that correction by $O_s(q^{-c_s})$ for the exceptional conductor $q$, with $c_s>0$. If present, $q\gg_B(\log N)^B$ for every fixed $B$ by Siegel's theorem and the exceptional-zero threshold of order $1/\log w$. Taking $B>E/c_s$ gives \eqref{gowers}, with possibly ineffective constants. Both models use the same nonintegral cutoff $w$, so strict and non-strict prime cutoffs agree. Use the smaller of the two absolute constants in the exceptional-zero thresholds $1-\beta<c/\log w$ for the common case. In that range the primitive exceptional character is unique.

If the zero in \cite{MTW} is outside the narrower threshold used in \cite{TT}, then $1-\beta\gg1/\log w$ and its correction on $t>\sqrt N$ is $O(\log N\exp(-c(\log N)^{9/10}))$. On the smaller initial segment the Gowers cube average is negligible by its support and the logarithmic supremum bound. This uses the conductor-dependent bound in \cite{TT}, not just a single fixed power of the logarithm.

First consider replacing $\Lambda$ by $M$ in the product. To bound the sum of absolute values of the discrepancies over $n$, multiply each by its sign $g(n)$ and sum. After telescoping, the distinguished factor is $(\Lambda-M)(F_j(n+jh))$. The directions of the $k+2$ factors including $g(n)\ind_I(n)$ and $\ind_{[1,H]}(h)$ are
\[
 (1,j)\ (j\in J),\qquad(1,0),\qquad(0,1).
\]
They are pairwise nonparallel. Work modulo a prime between $C N$ and $2C N$ with a sufficiently large fixed $C$. Use zero extensions, so the two interval factors select exactly the original rectangle. The normalized average is bounded by $O((\log N)^{k-1})\|\Lambda-M\|_{U^{k+1}[N]}$. Indeed for each other direction average a translation along its kernel, then apply Cauchy--Schwarz to remove that factor after division by its supremum. The distinguished argument changes by a nonzero multiple of the translation parameter. After $k+1$ steps these independent parameters give the Gowers cube. All fixed determinants are nonzero modulo the chosen prime. The normalization back to the rectangle loses $O_R((\log X)^R)$, absorbed by taking $E$ large. Replacing $\Lambda$ by $\theta$ costs $O(\sqrt X(\log X)^{k+1})$ in the sum over $n$ since for each $h$ only $O(\sqrt X\log X)$ arguments per factor are higher prime powers.

It remains to evaluate the model for each $n$. Write $F_j(n+jh)=u_j h+v_j$, where $u_j$ is the slope of $F_j$ times $j$ and $v_j=F_j(n)$. Each determinant $u_iv_j-u_jv_i$ is affine with nonzero leading coefficient when $i\ne j$. For large $X$ their product times $\prod_j u_j$ is a nonzero integer $D_n$ of magnitude $X^{O(1)}$. For $p\nmid D_n$ one has $\nu_p=k$. Beyond $w$ the generic factors contribute $1+O_k(1/w)$ and the exceptional ones $1+O_k(\log X/w)$ by the number of prime divisors. The product up to $w$ is at most $O((\log w)^k)$. This also proves convergence.

At this model evaluation step, first set aside any $n$ with $\nu_p(n)=p$ for some $p\le w$. Both the truncated model and the singular series vanish there. For instance $B(t)=6t+1$, $J=\{5\}$ and $n\equiv4\pmod5$ give $\nu_5=5$. On all remaining indices each form excludes at most one class at each such prime, whence $\nu_p(n)\le k$. This separation is made after the uniformity comparison.

For the truncated model count the $h$ avoiding the forbidden residues by the two Bonferroni truncations at consecutive orders near $K=\lfloor(\log X)^{1/3}\rfloor$. For a squarefree product $d$ of at most $K+1$ primes up to $w$, the simultaneous forbidden count is $H\nu_d/d+O(\nu_d)$, where $\nu_d=\prod_{p\mid d}\nu_p$. The total rounding loss is $\le (1+kw)^{K+2}=X^{o(1)}$. For the independent product the gap at order $l\asymp K$ is at most $(\sum_{p\le w}k/p)^l/l!$, smaller than every negative logarithmic power. After normalization this gives the desired model evaluation and proves \eqref{l1}.
\end{proof}
\section{Producing the centres and excluding extra primes}
\begin{lemma}\label{rough}
There are $\gg X/(\log X)^2$ indices satisfying \eqref{centres}.
\end{lemma}
\begin{proof}
Let $M_0$ be the product of primes dividing $2ac(ad-bc)$. Fix a residue $r$ modulo $M_0$ with $A(r)B(r)$ coprime to $M_0$, using admissibility. For each prime $X^{0.12}<q\le X^{0.125}$ take the multiset of $B(n)/q$ for $n\in I$, $n\equiv r\pmod{M_0}$, $q\mid B(n)$ and $A(n)$ prime. For squarefree $d'$ prime to $M_0$, the condition $d'\mid B(n)/q$ specifies a single class of $n$ modulo $M_0qd'$, including when $q\mid d'$. Thus $A(n)$ is restricted to a reduced residue class modulo $aM_0qd'$. Reduction follows from primitivity at primes dividing $a$, the choice of $r$, and the nonzero determinant at other primes dividing $qd'$. Write $U=\int_{aX+b}^{2aX+b}du/\log u$. The main term for the count is
\[
Y_q g_q(d'),\quad Y_q=\frac{U}{\varphi(aM_0)(q-1)},\qquad
g_q(p)=\begin{cases}1/(p-1)&p\nmid qM_0,\\1/q&p=q,\\0&p\mid M_0,\end{cases}
\]
with multiplicative extension. Here $\varphi$ is Euler's totient. Primes dividing $M_0$ do not divide any member. Take sieve level $D_0=X^{0.37}$ and cut-off $z=X^{0.18}$. If the sieve uses $p<z$, replace this cutoff by $\lfloor X^{0.18}\rfloor+1/2$, so that $s=0.37/0.18+o(1)$ remains strictly above two. The total of absolute remainder terms over $q$ and squarefree $d'\le D_0$ prime to $M_0$ is $O_C(X/(\log X)^C)$ for every fixed $C$ by Bombieri--Vinogradov \cite{BV}. Indeed the moduli are at most $aM_0 X^{0.495}$ and a given modulus has bounded multiplicity, since each possible $q$ is a prime divisor exceeding $X^{0.12}$. The two endpoints of the interval can be treated separately.

The functions $g_q$ satisfy the one-dimensional sieve product condition uniformly, by Mertens' formula and $1/(p-1)=1/p+O(p^{-2})$ away from the fixed exceptions. In particular $\prod_{p\le z}(1-g_q(p))\asymp1/\log X$. The lower linear sieve \cite{I} has positive factor $2e^\gamma\log(s-1)/s$ at $s=0.37/0.18\in(2,4)$, where $\gamma$ is Euler's constant. Summing the lower bounds gives $\gg X/(\log X)^2$ surviving pairs $(n,q)$ since $\sum_q 1/(q-1)\to\log(0.125/0.12)>0$. For these pairs $B(n)/q>1$ has all prime factors above $X^{0.18}$. Five such factors together with $q$ would exceed $X^{1.02}$, impossible for large $X$. Moreover $q$ is unique since it lies below the cut-off. This proves the lemma.
\end{proof}

\begin{proof} We finish Theorem \ref{main}. For $n$ in Lemma \ref{rough} the residue $h=0$ is locally permissible for every fixed small prime once $X$ is large. For $p>k$ outside the fixed prime divisors of the slopes $u_j$, the local product is bounded below by the product of $(1-k/p)/(1-1/p)^k$, which converges to a positive value. Thus $\SSer_F(n)\gg1$. By Lemma \ref{uniform} with $D=4$, all but $O(X/(\log X)^4)$ centres have $T_F(n)\gg1$ simultaneously for all the finitely many words. There are then $\gg H/(\log X)^k$ steps with all selected values prime.

We bound the steps with an extra prime $G_i(n+ih)$ for a fixed $i$. The $l=k+1$ forms in $h$ have nonzero slopes and pairwise nonzero determinants for large $n$. The new determinant at the same offset is $\pm i(ad-bc)$. Let $D'_n$ be the absolute product of slopes and pairwise determinants, so $1\le D'_n\le X^{O(1)}$. For $p\nmid D'_n$, $p>2l$, the forbidden count is $l$. Sieve only with these primes up to $y=\exp((\log X)^{1-1/(2l)})$. By the same Bonferroni argument, now truncated near $(\log X)^{1/(4l)}$, the rounding error is $X^{o(1)}$ and the normalized product error is smaller than any fixed inverse log power. By Mertens' formula the count is at most
\[
\ll H(\log y)^{-l}(\log\log X)^{O_l(1)}+X^{o(1)}+H(\log X)^{-2l}
=o(H/(\log X)^k).
\]
Indeed primes dividing $D'_n$ up to $\log X$ cost a power of $\log\log X$ and the sum of reciprocals of larger divisors that are prime is $O(1)$. All values exceed $y$. Deleting the $k$ possible extra-prime sets leaves the required lower bound. A finite union of the exceptional sets for different offset sets has the same order of magnitude.
\end{proof}

\section{Reflection and the zero offset}
The direction $(1,j)$ has determinant of absolute value $|j|$ with the centre direction $(1,0)$. For $J=\{0\}$ and $F_0=A(t)=t$, any prime divisor of $n$ annihilates the local product. Yet $T_F(n)=\theta(n)$ has sum asymptotic to $X$ on $I$ by the prime number theorem. Thus the mean absolute error estimate fails at zero.
For $J=\{\pm1,\ldots,\pm m\}$ take every $F_j=B$. Each realized step gives $m$ different Goldbach representations of $2B(n)$,
\[
 B(n-jh)+B(n+jh)=2B(n),\quad 1\le j\le m.
\]
All $2m$ corresponding $A$ values are composite. Even with $A(n)$ prime this does not force $B(n)$ prime. In a separate finite example, $n=5070068$ has $A(n)=30420407$ prime and $B(n)=30420409=3229\cdot9421$ for the twin forms. The accompanying table specifies a step for each of the 64 words on $J=\{-3,-2,-1,1,2,3\}$, with no restriction beyond positivity of the indices. This illustrates the pattern property independently of the asymptotic step bound. For a smaller numerical example take $A=6t-1,B=6t+1,n=7392,h=385$. With $X=6000$, $R=0$ and $J=\{\pm1,\pm2,\pm3\}$ the step satisfies $h\le H=500$. The three pairs are $(42043,46663)$, $(39733,48973)$ and $(37423,51283)$. The centre has $A(n)=44351$ prime and $B(n)=44353=17\cdot2609$.

There is a sharper comparison for the selected-prime counts $T_F$, which do not impose compositeness in the other row. For any fixed $J$ take every $F_j=B$ and define
\[
 r_p=\#\{cj\bmod p:j\in J,\ cj\not\equiv0\pmod p\},\qquad
 C_J=\prod_p\frac{1-r_p/p}{(1-1/p)^k}.
\]
The product is positive since $r_p<p$ and eventually $r_p=k$. When $p\nmid B(n)$ the forbidden residues are $-B(n)/(cj)$ for nonzero $cj\bmod p$, so $\nu_p=r_p$. For $P^-(B(n))>X^\eta$ with fixed $0<\eta<1$, at the remaining prime divisors $\nu_p=1$ for large $X$. There are $O_\eta(1)$ of them. Thus $\SSer_F(n)=C_J+O_{J,c,\eta}(X^{-\eta})$. For any complex weights $|u(n)|\le1$ supported on these rough centres, Lemma \ref{uniform} implies
\begin{equation}\label{transfer}
\boxed{\displaystyle\sum_{n\in I}u(n)T_F(n)=C_J\sum_{n\in I}u(n)+O_{D,\eta}(X/(\log X)^D).}
\end{equation}
For example $u$ may indicate the centres of Lemma \ref{rough} or the unknown simultaneous prime centres. For the latter set the error may exceed the main term. This compares averages on sets of sufficient size, without an assertion that individual centres are indistinguishable. When $j=0$ the direction $(1,0)$ repeats the direction of the test weight, and the proof of Lemma \ref{uniform} no longer applies. Formula \eqref{transfer} alone supplies no lower bound for the weight's total mass.

\section{Intersections on a ring}
On a ring with distinct labels $t_0,\ldots,t_{m-1}$, draw a polygon through those labels prime in row $A$, and similarly for $B$, in cyclic order. A common vertex is exactly a simultaneous prime index. Intersections of chord interiors count something different. For $A=6t-1,B=6t+1$ use six consecutive labels $19125,\ldots,19130$. The row of the unique prime in each column is $A,B,A,B,A,B$. The two triangles have six proper crossings. For ten consecutive labels perfect alternation is impossible, since five positions of either parity exhaust the residues modulo five.

\paragraph{A common residue is weaker than a common integer.}
Suppose that the ring instead identifies all positive indices modulo $M$. Mark a residue if it contains infinitely many prime indices of the given row. Dirichlet's theorem gives exactly the residues with $\gcd(A(r),M)=1$ in row $A$, because $\gcd(aM,A(r))=\gcd(M,A(r))$. The analogous assertion holds in row $B$. By the Chinese remainder theorem the common marks number
\[
 M\prod_{p\mid M}(1-\rho_p/p),\qquad \rho_p=\#\{r\bmod p:p\mid A(r)B(r)\}.
\]
Even compatible marks at every modulus need not lift to a common positive index in that family of classes. For $6t\pm1$ the residue zero works for every $M$, whereas no positive integer is divisible by all $M$. For a quantitative comparison let $t_A,t_B$ be two prime witnesses at one such mark. A bound $|t_A-t_B|<M$ would force equality. For the zero mark this bound for unbounded $M$ would even force infinitely many twin pairs with index divisible by $M$ along those moduli. Dirichlet's theorem alone gives no such distance bound.

\paragraph{An exact geometric criterion.} On $m$ distinct equally spaced sites let $V,W$ be the two vertex sets and let $P,Q$ be their convex hulls in the unit disk. Then $(P\cap Q)\cap S^1=V\cap W$ by strict convexity. In the absence of common vertices, every point of $P\cap Q$ has radius at most $\cos(\pi/m)$, since its direction is at angular distance at least $\pi/m$ from every vertex of at least one polygon. In fact, for $m\ge4$ a sharper bound is $\cos(2\pi/m)/\cos(\pi/m)$ throughout the intersection. To see this, if the direction lies between two adjacent sites, a polygon omitting the left site lies behind the chord joining its neighbours, and likewise on the right. Both constraints hold for the intersection. Use the closer omitted site, whose angular distance is at most $\pi/m$, and project onto its radius. Alternating vertices attain equality for even $m\ge6$. Consequently Theorem \ref{main} realizes the sharp bound for arbitrarily large even rings, approaching radius one with deficit $3\pi^2/(2m^2)+O(m^{-4})$. The radial test certifies coincidence but still requires an arithmetic estimate to reach the boundary.

\paragraph{Status.} This is a derivation from established analytic inputs, without a priority claim or independent referee verification. Neither the twin prime conjecture nor binary Goldbach is settled. The finite checks supplied with this note test the examples and local formulas only.
\paragraph{Contributions and use of AI.} Hugejile Liang proposed the research problems, the principal claims and the overall research design, and directed the work. OpenAI Codex (GPT-6.3 Astra, accessed through the Codex application, December 2026) assisted in parts of the derivations, in literature and novelty searches, in writing and checking numerical code and examples, and in drafting and revising the text. The text is a mix of human-written and AI-generated material. All arguments, computations and references were checked and verified by the author, who understands every statement in the manuscript and takes full responsibility for its content.
\paragraph{Funding.} This research received no funding.
\paragraph{Competing interests.} The author declares no competing interests.
\paragraph{Data availability.} The mathematical arguments are given in the text. Supporting computational material is supplied separately.

\par\bigskip\noindent Hugejile Liang, Independent Researcher, Tianjin, China\par\noindent ORCID: 0009-0005-4519-0367\quad\texttt{583314928@qq.com}\end{document}